\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\st}[1]{#1^{(-1)}}
\newcommand{\Cy}[1]{C_{#1}}

\newcommand{\NTypes}{503}
\newcommand{\NYes}{110}
\newcommand{\NNo}{393}
\newcommand{\NMinus}{1{,}053{,}828}
\newcommand{\NNodes}{6{,}774{,}372{,}879}
\newcommand{\NNodesNo}{5{,}230{,}356{,}434}
\newcommand{\OrderTable}{%
$\Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}$ & 10{,}795 & 19{,}074{,}765\\
$\Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{4}$ & 6{,}763 & 216{,}326{,}001\\
$\Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{8}$ & 5{,}771 & 177{,}043{,}898\\
$\Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{4}\times \Cy{4}$ & 5{,}771 & 203{,}575{,}110\\
$\Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{16}$ & 5{,}531 & 109{,}892{,}103\\
$\Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{4}\times \Cy{8}$ & 5{,}531 & 123{,}276{,}840\\
$\Cy{2}\times \Cy{2}\times \Cy{2}\times \Cy{32}$ & 5{,}475 & 65{,}444{,}223\\
$\Cy{2}\times \Cy{2}\times \Cy{4}\times \Cy{4}\times \Cy{4}$ & 5{,}531 & 149{,}469{,}282\\
$\Cy{2}\times \Cy{2}\times \Cy{4}\times \Cy{16}$ & 5{,}475 & 72{,}550{,}792\\
$\Cy{2}\times \Cy{2}\times \Cy{8}\times \Cy{8}$ & 5{,}475 & 72{,}936{,}070\\
$\Cy{2}\times \Cy{2}\times \Cy{64}$ & 5{,}463 & 41{,}038{,}189\\
$\Cy{2}\times \Cy{4}\times \Cy{4}\times \Cy{8}$ & 5{,}475 & 86{,}593{,}266\\
$\Cy{2}\times \Cy{4}\times \Cy{32}$ & 5{,}463 & 44{,}543{,}922\\
$\Cy{2}\times \Cy{8}\times \Cy{16}$ & 5{,}463 & 44{,}954{,}160\\
$\Cy{2}\times \Cy{128}$ & 5{,}461 & 28{,}211{,}228\\
$\Cy{4}\times \Cy{4}\times \Cy{4}\times \Cy{4}$ & 5{,}475 & 107{,}837{,}862\\
$\Cy{4}\times \Cy{4}\times \Cy{16}$ & 5{,}463 & 51{,}303{,}550\\
$\Cy{4}\times \Cy{8}\times \Cy{8}$ & 5{,}463 & 53{,}511{,}296\\
$\Cy{4}\times \Cy{64}$ & 5{,}461 & 29{,}658{,}668\\
$\Cy{8}\times \Cy{32}$ & 5{,}461 & 30{,}087{,}812\\
$\Cy{16}\times \Cy{16}$ & 5{,}461 & 29{,}386{,}183\\
$\Cy{256}$ & 5{,}461 & 21{,}323{,}468\\
}

\title[Abelian group-developed weighing matrices of weight 9]{Group-developed weighing
matrices of weight 9 over abelian groups:\\ a computer-assisted classification}
\author{A. J. Johnson}
\date{Version 1.3, 17 December 2026 (version 1.0: 4 December 2026). Preprint, not peer
reviewed. Machine-drafted: no human has checked the argument or the programs.}

\begin{document}

\begin{abstract}
Let $G$ be a finite abelian group of order greater than $9$. We give a computer-assisted
argument that a $G$-developed weighing matrix of weight $9$ exists if and only if $G$ has a
subgroup isomorphic to $\Cy{13}$, $\Cy{24}$ or $\Cy3\times\Cy3$. The ``only if'' direction
implies Conjecture~3 of Arasu and Hollon (2013). The ``if'' direction, which the
conjecture does not assert, follows from known constructions; in it the alternative
``$24$ divides $|G|$'' of the conjecture is replaced by the stronger ``$G$ has an element of
order $24$''. For the ``only if'' direction, a theorem of Leung and
Schmidt (2018) writes every such matrix as a sum of translates of mutually orthogonal blocks
over a subgroup of order at most $2^{8}$, and a short counting argument on the blocks
shows that a counterexample would give one on an abelian group of order between $10$ and
$256$. The \NTypes{} abelian groups of these orders
are then treated by an exhaustive search; the completeness of the search procedure is
proved in the text, and a program implements it. Proved by
hand in the text: the constructions, the reduction from the cited theorem to orders $10$ to
$256$, and the completeness of the search. Resting on computation: the run of the search, which an
independently written second search reproduces on every group. Checked in Lean~4 with
Mathlib: the preliminary lemmas, the constructions and the reduction, with the theorem of Leung and Schmidt and the
result of the search as explicit hypotheses. The text and the programs were written by AI
systems, and no person has checked the mathematics.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a finite group, written multiplicatively. For $X=\sum_{g\in G}a_g g$ in the
integral group ring $\Z[G]$ write $\st{X}=\sum a_g g^{-1}$ and $\supp(X)=\{g:a_g\ne0\}$.
For a positive integer $n$, a \emph{$G$-developed} (or \emph{$G$-invariant})
\emph{weighing matrix of weight $n$} is a $|G|\times|G|$ matrix $M=(m_{f,g})$ with entries
in $\{-1,0,1\}$, $MM^{T}=nI$ and $m_{fk,gk}=m_{f,g}$ for all $f,g,k\in G$. Such a matrix
exists if and only if there is an $X=\sum a_g g\in\Z[G]$, related to $M$ by
$m_{f,g}=a_{fg^{-1}}$, with coefficients in $\{-1,0,1\}$ and
\begin{equation}\label{eq:w}
X\st{X}=n
\end{equation}
(see \cite[Lemma~1]{LS18}). We write $W(G,n)$ for such an $X$. For cyclic $G$ these are
the circulant weighing matrices; in the language of sequences and arrays they are the
perfect ternary sequences (for cyclic $G$) and arrays of energy $n$.

The weight is a square, $n=s^{2}$, since the trivial character maps \eqref{eq:w} to
$(\sum a_g)^{2}=n$. Weight $1$ is trivial, and for weight $4$ and abelian $G$ the existence question is
settled in \cite[Theorem~4.1]{AH13}. For weight $9$ and
cyclic $G$, Ang, Arasu, Ma and Strassler \cite{AAMS08} proved that a $W(\Cy{v},9)$ exists
if and only if $13\mid v$ or $24\mid v$. For abelian groups, Arasu and Hollon stated the
following.

\begin{quote}
\textbf{Conjecture 3 of \cite{AH13}} (in our notation). If $G$ is abelian of order $n$ and
a $W(G,9)$ exists, then $n\ge13$ and one of the following is true: $13$ divides $n$;
$24$ divides $n$; $G$ contains a subgroup isomorphic to $\Cy3\times\Cy3$.
\end{quote}

They remark that the converse fails, since $\Cy2\times\Cy3\times\Cy4$ has order $24$ and
no $W(G,9)$. The main result of this note is the following.

\begin{theorem}\label{thm:main}
Let $G$ be a finite abelian group with $|G|>9$. A $W(G,9)$ exists if and only if $G$ has a
subgroup isomorphic to $\Cy{13}$, to $\Cy{24}$ or to $\Cy3\times\Cy3$.
\end{theorem}

A finite abelian group contains $\Cy{13}$ exactly when $13$ divides its order. It
contains $\Cy{24}$ exactly when it has an element of order $24$, which implies that $24$
divides the order but is stronger: $\Cy2\times\Cy3\times\Cy4=\Cy2\times\Cy{12}$ has
exponent $12$. So the ``only if'' direction of Theorem~\ref{thm:main} implies Conjecture~3: a group
containing $\Cy{13}$ or $\Cy{24}$ has order at least $13$, and a group of order above $9$
containing $\Cy3\times\Cy3$ has order at least $18$. The ``if'' direction is a sufficient
condition that the conjecture does not contain; together the two give a classification.
The conjecture already appears in Hollon's thesis \cite[Conjecture~36]{Hol10}. The only
group of order at most $9$ that contains a seed is $\Cy3\times\Cy3$ itself, and it
carries no $W(G,9)$ (Lemma~\ref{lem:small}); this is the reason for the hypothesis
$|G|>9$.

\begin{corollary}\label{cor:minimal}
The abelian groups that carry a $W(G,9)$ and have no proper subgroup carrying one are
$\Cy{13}$, $\Cy{24}$, $\Cy3\times\Cy9$, $\Cy3\times\Cy3\times\Cy3$ and
$\Cy3\times\Cy{3p}$ for the primes $p\notin\{3,13\}$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:minimal} from Theorem~\ref{thm:main}]
Let $G$ carry a $W(G,9)$ with no proper subgroup carrying one. By the theorem $G$
contains a seed. If it contains $\Cy{13}$ or $\Cy{24}$, that subgroup carries a matrix,
so $G$ equals it. Otherwise $G$ contains $H\cong\Cy3\times\Cy3$ and $|G|>9$; a subgroup
$K$ with $H<K\le G$ and $|K:H|=p$ prime carries a matrix, so $G=K$ has order $9p$. For
$p=3$ this gives $\Cy3\times\Cy9$ or $\Cy3^{3}$, for $p\ne3$ it gives
$\Cy3\times\Cy{3p}$, and $p=13$ is excluded because $\Cy{13}$ would be a proper subgroup
with a matrix. Conversely each listed group carries a matrix, and its proper subgroups
have order at most $9$ or are cyclic of order $12$ or of order $p$ or $3p$ with
$p\notin\{3,13\}$. Those of order at most $9$ (among them the subgroups of order $9$ of
$\Cy3\times\Cy9$, $\Cy3^3$ and $\Cy3\times\Cy{3p}$) carry no matrix by
Lemma~\ref{lem:small}; the others are seed-free of order above $9$, so they carry none by
Theorem~\ref{thm:main}.
\end{proof}

\subsection*{How the argument is organised}
Section~\ref{sec:prelim} fixes notation. Section~\ref{sec:constructions} proves the
``if'' direction with known constructions. Section~\ref{sec:reduction} proves that a group
without the three subgroups that carries a $W(G,9)$ would give such a group of order
between $10$ and $256$; this uses one cited theorem, Theorem~4 of Leung and Schmidt
\cite{LS18}. Section~\ref{sec:finite} treats the \NTypes{} abelian groups of order $10$
to $256$ by an exhaustive search and proves that the search misses nothing.
Section~\ref{sec:status} lists what the claim rests on and what has not been done.
Programs, data and reports are cited below by their file names; they are in the
accompanying Zenodo record \cite{Dep}, and the Python programs with their data are also
attached to this preprint.

\subsection*{Status}
This is a computer-assisted argument written by an AI system. No human has checked it.
We do not claim that Theorem~\ref{thm:main} is new: a search of the literature (described
in Section~\ref{sec:status}) found no proof of Conjecture~3 and no statement of
Theorem~\ref{thm:main}, but such a search can miss things. Until a person has read
Sections~\ref{sec:reduction} and~\ref{sec:finite} and re-run the search,
Theorem~\ref{thm:main} should be read as a claim with a complete written argument and
reproducible evidence, not as an established result.

\section{Preliminaries}\label{sec:prelim}

From now on $G$ is a finite abelian group. A character $\chi$ of $G$ extends linearly to
a ring homomorphism $\Z[G]\to\C$, and $\chi(\st{X})=\overline{\chi(X)}$. By Fourier
inversion, $X=Y$ in $\Z[G]$ if and only if $\chi(X)=\chi(Y)$ for every character $\chi$.
Hence \eqref{eq:w} is equivalent to $|\chi(X)|^{2}=n$ for all $\chi$.

\begin{lemma}\label{lem:basic}
Let $X$ be a $W(G,n)$.
\begin{enumerate}
\item $Xg$, $-X$ and $\st{X}$ are $W(G,n)$ for every $g\in G$.
\item If $G\le G'$, then $X$, read in $\Z[G']$, is a $W(G',n)$.
\item $X$ has exactly $n$ nonzero coefficients, and their sum is $s$ or $-s$, where
$n=s^{2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) and (2) are immediate from \eqref{eq:w}. The coefficient of the identity in $X\st{X}$
is $\sum a_g^{2}$, the number of nonzero coefficients, and the trivial character gives
$(\sum a_g)^{2}=n$.
\end{proof}

So after replacing $X$ by $-X$, a $W(G,9)$ has six coefficients $+1$ and three
coefficients $-1$. We write $X=P-N$ with $P,N\subseteq G$ disjoint, $|P|=6$, $|N|=3$, and
identify a subset with the sum of its elements.

\begin{lemma}\label{lem:small}
No abelian group of order at most $9$ carries a $W(G,9)$.
\end{lemma}

\begin{proof}
The support has nine elements, so $|G|=9$ and every coefficient is $\pm1$. For
$g\ne1$ the coefficient of $g$ in $X\st{X}$ is then a sum of nine terms $\pm1$, which is
odd and cannot be $0$.
\end{proof}

We call $\Cy{13}$, $\Cy{24}$ and $\Cy3\times\Cy3$ the \emph{seeds}, and say that $G$ is
\emph{seed-free} if it has no subgroup isomorphic to one of them.

\begin{lemma}\label{lem:seeds}
Let $G$ have invariant factors $n_1\mid n_2\mid\dots\mid n_r$. Then $G$ contains
$\Cy{13}$ if and only if $13\mid n_r$; it contains $\Cy{24}$ if and only if $24\mid n_r$;
it contains $\Cy3\times\Cy3$ if and only if $r\ge2$ and $3\mid n_{r-1}$. If $G$ is
seed-free, then so are all subgroups of $G$ and the group $G\times\Cy2$.
\end{lemma}

\begin{proof}
The exponent of $G$ is $n_r$, and an abelian group has an element of order $m$ exactly
when $m$ divides its exponent. The number of invariant factors divisible by $3$ is the
rank of the Sylow $3$-subgroup. Subgroups of a seed-free group are seed-free by
definition. The group $G\times\Cy2$ has the same Sylow $3$- and $13$-subgroups as $G$,
and its exponent is divisible by $8$ only if that of $G$ is.
\end{proof}

\section{Existence}\label{sec:constructions}

Nothing in this section is new. Circulant weighing matrices of weight $9$ and orders
$13$ and $24$ are constructed in \cite[Examples~1 and~2]{AAMS08}; the two given below
were found by our search. We compare them under the maps $x\mapsto x^{u}t$ ($u$ prime to the
order, $t\in G$) and negation. Negation changes the coefficient sum from $3$ to $-3$, so it
never relates two elements with six coefficients $+1$, and all comparisons below preserve
both signs. Three different counts occur and should not be confused: the number of classes,
the number of elements with six coefficients $+1$, and the number of solutions with a fixed
canonical minus set in the sense of Section~\ref{sec:finite}. On $\Cy{13}$ these are $2$
classes, $104$ elements ($52$ in each class) and $4$ solutions; on $\Cy{24}$ they are $1$
class, $48$ elements and $1$ solution.

At order $13$, Seberry and Wehrhahn \cite[Section~4]{SW78} report the two classes,
describing a conjecture of Hain and a computation of Eades; Hain's thesis (Australian
National University, 1977) gives two inequivalent examples of order $13$ after its
display~(2.8). We have not compared their notion of equivalence with ours. Example~1 of
\cite{AAMS08} is a word on $\Cy{26}$; reduced modulo $13$ it has negative exponents
$\{4,10,12\}$ and positive exponents $\{1,2,3,5,6,9\}$, and $x^{k}\mapsto x^{7k+10}$ sends our
set on $\Cy{13}$ to it. At order $24$, the single class is also Theorem~5.1 of Schmidt and
Smith \cite{SS13}: with $\alpha=x^{8}$ and $\delta=x^{3}$ their normal form
$-1+(1-\delta^{4})(\delta+\delta^{3})+(\alpha+\alpha^{2})(1+\delta^{4})$ is Example~2 of
\cite{AAMS08} in these generators, and $x\mapsto x^{5}$ sends our set to it. In Gordon's
table of circulant weighing matrices \cite{GorCW} (file \texttt{cwm.json} at commit
\texttt{a0b0e52c}, which lists the positive exponents first and indexes a
$\mathrm{CW}(v,s^{2})$ by $s$), $x^{k}\mapsto x^{4k+1}$ sends our set on $\Cy{13}$ to the
second entry for $\mathrm{CW}(13,3)$, no such map reaches the first entry, which lies in the
other class, and $x^{k}\mapsto x^{5k+9}$ sends our set on $\Cy{24}$ to the entry for
$\mathrm{CW}(24,3)$. The counts come from an exhaustive search, \texttt{check\_examples.py};
each stated map is checked by applying it to the nine elements of the support.

The third construction is the orthogonal pair of Arasu and Linthicum, as given in
\cite[Theorem~3.9 and the remark after it]{AH13}, at $p=3$, where the sum in that
construction is empty. Arasu and Hollon apply it to the groups $L\times\Cy{p}\times\Cy{p}$
\cite[Theorem~4.3]{AH13} and to $\Cy{p}\times\Cy{p^{2}}$ \cite[Theorem~4.4]{AH13}, which at
$p=3$ includes $\Cy3\times\Cy9$, where $\Cy3\times\Cy3$ is not a direct factor. We state it
for every $G$ containing $\Cy3\times\Cy3$, with $z$ in any coset of $H$ other than $H$
itself, and write it out so that it can be checked directly. The condition on $z$ is
needed: the norm computation holds for every $z$, but for $z\in H$ the two blocks overlap
(for $z=1$ the coefficient at $ab$ is $2$) and the sum does not have coefficients in
$\{-1,0,1\}$.

\begin{proposition}\label{prop:exist}
If $|G|>9$ and $G$ contains a seed, then a $W(G,9)$ exists.
\end{proposition}

\begin{proof}
For the two cyclic seeds we give a $W(H,9)$ on the subgroup $H$ and use
Lemma~\ref{lem:basic}(2). For $\Cy3\times\Cy3$ the subgroup itself carries no matrix; we
give two blocks in $\Z[H]$ and assemble the matrix in $G$.

\emph{$\Cy{13}=\langle x\rangle$.} Take
$P=\{x^{3},x^{5},x^{8},x^{10},x^{11},x^{12}\}$ and $N=\{1,x,x^{4}\}$.

\emph{$\Cy{24}=\langle x\rangle$.} Take
$P=\{x^{4},x^{8},x^{15},x^{16},x^{20},x^{21}\}$ and $N=\{1,x^{3},x^{9}\}$.

In both cases $X=P-N$ satisfies \eqref{eq:w} with $n=9$. This is a finite check of $12$,
respectively $23$, coefficients; the program \texttt{w9\_classify.py} performs it. By hand:
\eqref{eq:w} says that, off the identity, the $30+6$ ordered quotients $uv^{-1}$ with $u\ne v$
both in $P$ or both in $N$ form the same multiset as the $18+18$ ordered quotients with one
of $u,v$ in $P$ and the other in $N$.

\emph{$\Cy3\times\Cy3$.} Let $H=\langle a\rangle\times\langle b\rangle\le G$ with $a,b$ of
order $3$, and let $L_1=\langle a\rangle$, $L_2=\langle b\rangle$, $L_3=\langle ab\rangle$,
$L_4=\langle ab^{2}\rangle$ be the four subgroups of order $3$ of $H$. Put
\[
A=H-L_1-L_2,\qquad B=L_3-L_4 .
\]
$A$ has coefficient $-1$ at the identity, $0$ on the other elements of $L_1\cup L_2$ and
$+1$ on the remaining four elements; $B$ has coefficient $0$ at the identity, $+1$ at
$ab,a^{2}b^{2}$ and $-1$ at $ab^{2},a^{2}b$. Let $\chi$ be a character of $H$. If $\chi$
is trivial, then $\chi(A)=9-3-3=3$ and $\chi(B)=0$. Otherwise the kernel of $\chi$ is
exactly one $L_i$, and $\chi(H)=0$, $\chi(L_i)=3$, $\chi(L_j)=0$ for $j\ne i$. So
$(\chi(A),\chi(B))$ is $(-3,0)$ for $i\in\{1,2\}$, $(0,3)$ for $i=3$ and $(0,-3)$ for
$i=4$. In every case $|\chi(A)|^{2}+|\chi(B)|^{2}=9$ and $\chi(A)\overline{\chi(B)}=0$,
that is,
\begin{equation}\label{eq:pair}
A\st{A}+B\st{B}=9,\qquad A\st{B}=0 .
\end{equation}
Since $|G|>9$ there is a $z\in G\setminus H$. Then $X=A+zB$ has coefficients in
$\{-1,0,1\}$, because $A$ and $zB$ live on different cosets of $H$, and by
\eqref{eq:pair}
\[
X\st{X}=A\st{A}+B\st{B}+z^{-1}A\st{B}+zB\st{A}=9. \qedhere
\]
\end{proof}

\section{Reduction to groups of order at most 256}\label{sec:reduction}

We use the following theorem of Leung and Schmidt. We state it in the form in which it
is proved in \cite{LS18}: their Theorem~4 is deduced from their Theorem~18, whose
conclusions (i) to (iii) are the three properties below, and the case of a small group
is $K=1$. We read the statement and the proof in the authors' preprint dated 10 October
2016, as did the second referee of Remark~\ref{rem:source}(b); neither could open the
journal version, so theorem numbers and wording there are unchecked.

\begin{theorem}[Leung and Schmidt \cite{LS18}]\label{thm:ls}
Let $X$ be a $W(G,n)$ with $G$ finite abelian. Then there are a subgroup $H\le G$ with
$|H|\le2^{n-1}$, an integer $K\ge1$, elements $g_1,\dots,g_K$ of $G$ and nonzero
$X_1,\dots,X_K\in\Z[H]$ such that
\[
X=\sum_{i=1}^{K}X_ig_i,\qquad \supp(X_ig_i)\cap\supp(X_jg_j)=\emptyset\ \ (i\ne j),
\qquad X_iX_j=0\ \ (i\ne j).
\]
\end{theorem}

Three consequences are used below. First, since the supports $\supp(X_ig_i)$ are
disjoint and $X$ has coefficients in $\{-1,0,1\}$, so has every $X_i$, and the sizes of
the supports of the $X_i$ add up to the size of the support of $X$. Second, the
condition $X_iX_j=0$ says that $\chi(X_i)\chi(X_j)=0$ for every character $\chi$ of $H$;
this is the same as $\chi(X_i)\overline{\chi(X_j)}=0$ for every $\chi$, so it is
equivalent to $X_i\st{X_j}=0$. Third, expanding $X\st{X}=n$ and dropping the cross terms,
which vanish by the second point, gives
\begin{equation}\label{eq:blocks}
\sum_{i=1}^{K}X_i\st{X_i}=n .
\end{equation}
We do not assume that the $g_i$ lie in distinct cosets of $H$.

\begin{proposition}\label{prop:reduce}
Suppose a $W(G,9)$ exists. Then there is a subgroup $H\le G$ such that either
\begin{enumerate}
\item a $W(H,9)$ exists and $10\le|H|\le256$, or
\item a $W(H\times\Cy2,9)$ exists and $5\le|H|\le20$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:ls} with $n=9$, so $|H|\le256$, and let $\chi$ be a character of
$H$. Since $\chi(X_i)\chi(X_j)=0$ for $i\ne j$, at most one of the numbers $\chi(X_i)$ is
nonzero, and since $\sum_i|\chi(X_i)|^{2}=9$ by \eqref{eq:blocks}, exactly one is nonzero
and it has absolute value $3$.

\emph{Sizes of the supports.} Fix $i$. As $X_i\ne0$, some character has
$\chi(X_i)\ne0$, hence $|\chi(X_i)|=3$. A sum of $m$ complex numbers of absolute value
$1$ has absolute value at most $m$, so $|\supp(X_i)|\ge3$. For the trivial character
$\chi_0$ the values $\chi_0(X_i)$ are the coefficient sums; exactly one of them is $\pm3$
and the others are $0$. The coefficient sum has the parity of the size of the support. So
exactly one block has odd support, and every other block has even support of size at
least $4$. The sizes of the supports add up to $9$ (Lemma~\ref{lem:basic}(3) and the
first consequence above). With three or more blocks the sum would be at least $3+4+4$.
Hence either $K=1$, or $K=2$ and the two sizes are $\{3,6\}$ or $\{5,4\}$.

\emph{One block.} Then $X=X_1g_1$ and $X_1$ is a $W(H,9)$. By Lemma~\ref{lem:small},
$|H|\ge10$, which is case (1).

\emph{Two blocks.} We have $X_1\st{X_1}+X_2\st{X_2}=9$ and $X_1\st{X_2}=0$, and
$|\supp(X_1)|\cdot|\supp(X_2)|\le20$. For $h\in H$ put $Y_h=X_1+hX_2\in\Z[H]$. Then
\[
Y_h\st{Y_h}=X_1\st{X_1}+X_2\st{X_2}+h^{-1}X_1\st{X_2}+hX_2\st{X_1}=9 .
\]
The supports of $X_1$ and $hX_2$ meet only if $h=uv^{-1}$ with $u\in\supp(X_1)$,
$v\in\supp(X_2)$, which is at most $20$ values of $h$. If $|H|>20$, choose $h$ outside
this set; then $Y_h$ has coefficients in $\{-1,0,1\}$ and is a $W(H,9)$ with
$20<|H|\le256$, which is case (1). If $|H|\le20$, let $t$ generate $\Cy2$ and take
$Y=X_1+tX_2\in\Z[H\times\Cy2]$. Its two parts lie on different cosets of $H$, so its
coefficients are in $\{-1,0,1\}$, and the same computation gives $Y\st{Y}=9$. Since $H$
contains a support of size at least $5$, we get $|H|\ge5$, which is case (2).
\end{proof}

\begin{corollary}\label{cor:reduce}
If no seed-free abelian group of order between $10$ and $256$ carries a weighing matrix
of weight $9$, then no seed-free abelian group carries one.
\end{corollary}

\begin{proof}
Let $G$ be seed-free with a $W(G,9)$ and take $H$ as in Proposition~\ref{prop:reduce}.
By Lemma~\ref{lem:seeds}, $H$ and $H\times\Cy2$ are seed-free. In case (1) the group $H$
has order between $10$ and $256$. In case (2) the group $H\times\Cy2$ has order between
$10$ and $40$.
\end{proof}

\begin{remark}\label{rem:source}
Two points about the source. (a) The proof of \cite[Theorem~4]{LS18} first translates
$X$ so that the identity lies in its support and applies Theorem~18 inside the group
generated by the support. In detail: choose $s\in\supp(X)$, put $T=Xs^{-1}$ and
$D=\langle\supp(T)\rangle$. Theorem~18 assumes that the element is proper, that is,
$\langle\supp(Td)\rangle=D$ for every $d\in D$, and that $|D|>2^{n-1}$. The first holds:
since $1\in\supp(T)$, the support of $Td$ contains $d$, so the group it generates contains
$\supp(Td)d^{-1}=\supp(T)$ and equals $D$. If $|D|\le2^{n-1}$, take $H=D$, $K=1$, $X_1=T$
and $g_1=s$. Otherwise apply Theorem~18 in $D$ with $m=d(D)$, the number of invariant
factors of $D$, whose product is $|D|>2^{n-1}$; a decomposition of $T$ with elements $g_i$
gives one of $X$ with $g_is$, so Theorem~\ref{thm:ls} holds for $X$ itself. Theorem~18(ii)
gives disjoint translated supports; the construction in the introduction of \cite{LS18}
places the blocks in distinct cosets, which is not needed here. (b) In the preprint of 10 October 2016, the statement of
Lemma~12 interchanges the numbers of columns of the two blocks of the transforming matrix
$T=(X\,|\,Y)$: it gives $X$ with $n-s$ and $Y$ with $s$ columns, while its equation~(3) and
the later use of $\mathrm{rank}_{\mathbb{Q}}(Y)=n-s$ need $X$ with $s$ and $Y$ with $n-s$
columns. Equation~(17) omits the factor $g_1g_{\ell-1}^{-1}$ in its first term, which
(14) gives. With the factor restored, multiplying by $X_1$ still removes the other terms
by (16), and since the factor is a unit, (18) follows as stated; the argument is unaffected.
We have not seen the journal version. We record this because the present argument depends
on that proof.
\end{remark}

\section{The groups of order 10 to 256}\label{sec:finite}

There are \NTypes{} abelian groups of order $10$ to $256$ up to isomorphism; \NYes{} of
them contain a seed and \NNo{} are seed-free (of the latter, $22$ have order $256$).

\begin{proposition}[computer-assisted]\label{prop:finite}
No seed-free abelian group of order between $10$ and $256$ carries a $W(G,9)$.
\end{proposition}

Theorem~\ref{thm:main} follows from Proposition~\ref{prop:exist},
Corollary~\ref{cor:reduce} and Proposition~\ref{prop:finite}. The evidence for
Proposition~\ref{prop:finite} is an exhaustive search. We describe it completely, because
its correctness is part of the argument.

\subsection{The search}
Fix $G$. By Lemma~\ref{lem:basic} we look for disjoint $P,N\subseteq G$ with $|P|=6$,
$|N|=3$ and $(P-N)\st{(P-N)}=9$.

\emph{Normalisation.} Fix a total order on $G$ with the identity first, and order
$3$-subsets lexicographically. The maps $N\mapsto N^{\varepsilon}t$ with
$\varepsilon=\pm1$ and $t\in G$ (where $N^{-1}=\st{N}$) form a group acting on the
$3$-subsets of $G$, and by Lemma~\ref{lem:basic}(1) the same maps applied to $P-N$ send
solutions to solutions. The image $N^{\varepsilon}t$ contains the identity exactly when
$t=n^{-\varepsilon}$ for some $n\in N$. So the at most six sets $Nn^{-1}$ and
$\st{(Nn^{-1})}$, $n\in N$, are precisely the members of the orbit of $N$ that contain
the identity. Call $N$ \emph{canonical} if it contains the identity and is the least of
these sets. The least one depends only on the orbit, so every orbit contains exactly one
canonical set, every solution is equivalent to one with canonical $N$, and it is enough
to search over canonical $N$. The program orders the elements of
$\Cy{n_1}\times\dots\times\Cy{n_r}$ lexicographically by their coordinate vectors, and
its output counts, for each canonical $N$, every $P$ such that $P-N$ is a solution.

\emph{Branching.} Fix a canonical $N$. For $Q\subseteq G\setminus N$ and $g\ne1$ let
$c_Q(g)$ be the coefficient of $g$ in $(Q-N)\st{(Q-N)}$:
\[
c_Q(g)=\#\{(u,v)\in Q^{2}\cup N^{2}:uv^{-1}=g\}
-\#\{(u,v)\in(Q\times N)\cup(N\times Q):uv^{-1}=g\}.
\]
Adding a new element to $Q$ can raise $c_Q(g)$ only through pairs of two elements of
$Q$ and lower it only through pairs of one element of $Q$ and one of $N$. The search
starts at $Q=\emptyset$ and calls the following procedure $\textsc{Extend}(Q)$.
\begin{enumerate}
\item[(0)] If $|Q|=6$: report $Q$ if $c_Q(g)=0$ for all $g\ne1$; return.
\item[(a)] If some $c_Q(g)>0$: choose such a $g$ and call $\textsc{Extend}(Q\cup\{p\})$
for each $p\notin Q\cup N$ of the form $p=ng$ or $p=ng^{-1}$, $n\in N$.
\item[(b)] Otherwise, if some $c_Q(g)<0$: choose such a $g$; call
$\textsc{Extend}(Q\cup\{p\})$ for each $p\notin Q\cup N$ of the form $p=qg$ or
$p=qg^{-1}$, $q\in Q$; and, if $|Q|\le4$, call $\textsc{Extend}(Q\cup\{x,xg^{-1}\})$ for
each $x$ with $x,xg^{-1}\notin Q\cup N$.
\item[(c)] Otherwise call $\textsc{Extend}(Q\cup\{x\})$ for every $x\notin Q\cup N$.
\end{enumerate}

The program runs this procedure with two additions, which we include in the statement.

\emph{Pruning.} Let $m=6-|Q|$. Before step (a) the program returns without calls if
\[
\sum_{g\ne1}\max(c_Q(g),0)>6m\qquad\text{or}\qquad
\sum_{g\ne1}\max(-c_Q(g),0)>2m|Q|+m(m-1).
\]

\emph{Repeated sets.} For a fixed $N$, the program keeps the collection of sets $Q$ on
which $\textsc{Extend}$ has been called, and a call on a set already in the collection
returns at once. The sets are stored exactly, as sorted tuples; no hashing is involved.
The choice of $g$ in (a) and (b) is a fixed function of $c_Q$, so what a call does
depends only on the set $Q$.

\begin{lemma}[completeness]\label{lem:complete}
Let $P-N$ be a solution with $N$ the fixed canonical set. Then
$\textsc{Extend}(\emptyset)$, with pruning and with the collection of repeated sets,
reports $P$.
\end{lemma}

\begin{proof}
We prove, by induction on $6-|Q|$, the claim: if a call $\textsc{Extend}(Q)$ with
$Q\subseteq P$ is the first call on the set $Q$, then $P$ is reported before that call
returns. Repeated calls are then covered too. If a call on $Q\subseteq P$ returns at once
because $Q$ is in the collection, the first call on $Q$ was made earlier and has already
returned, since the calls run one at a time and every call made inside a call on $Q$ is on
a strictly larger set; by the claim, $P$ has been reported.

So let the call be the first one on $Q$. If $Q=P$, step (0) reports it. Let
$Q\subsetneq P$ and $m=6-|Q|$.

The pruning does not apply: the $m$ elements of $P\setminus Q$ create exactly $6m$
ordered pairs with $N$, each lowering one coefficient by $1$, and exactly
$2m|Q|+m(m-1)$ new ordered pairs inside $P$, each raising one coefficient by $1$. Since
$c_P(g)=0$ for all $g\ne1$, the positive coefficients of $c_Q$ sum to at most $6m$ and
the negative ones to at most $2m|Q|+m(m-1)$ in absolute value.

It remains to show that the call makes a call $\textsc{Extend}(Q')$ with
$Q\subsetneq Q'\subseteq P$. If that is the first call on $Q'$, the induction hypothesis
applies to it; otherwise the first call on $Q'$ has already returned, and by the induction
hypothesis it has reported $P$. In case (a), $c_Q(g)>0=c_P(g)$. Passing from $Q$ to $P$ adds only
elements of $P\setminus Q$, and the coefficient at $g$ can decrease only through an
ordered pair $(p,n)$ or $(n,p)$ with $p\in P\setminus Q$, $n\in N$ and quotient $g$,
that is, $p=ng$ or $p=ng^{-1}$. Such a $p$ exists, it is not in $Q\cup N$, and
$Q'=Q\cup\{p\}$ is one of the calls. In case (b), $c_Q(g)<0=c_P(g)$, so $P$ contains an
ordered pair $(u,v)$ with $uv^{-1}=g$ that is not a pair of $Q$. If exactly one of $u,v$
is in $Q$, the other is $qg$ or $qg^{-1}$ for a $q\in Q$ and lies in $P\setminus Q$; this
is one of the single-element calls. If neither is in $Q$, then $u\ne v$ because $g\ne1$,
$|Q|\le4$, and $Q'=Q\cup\{u,ug^{-1}\}$ is one of the two-element calls. In case (c),
every element of $P\setminus Q$ gives a call.
\end{proof}

\subsection{The run}
The program is \texttt{w\_exhaust.cpp} (C++17, about 300 lines, integer arithmetic only,
no randomness, no threads). Its source, with SHA-256 \texttt{39d0be51\ldots71da347b},
accepts groups of order at most $255$. The run uses a copy in which the one comparison
\texttt{v > 255} is changed to \texttt{v > 256} (SHA-256 of the copy
\texttt{6dd57d82\ldots d9b9d8b4}); the driver makes this copy and checks both the pin and
that order $257$ is refused. The tables of the program have $256$ entries and its stored
sets use one byte per element, so order $256$ is the largest that fits. The driver
\texttt{w9\_classify.py} lists the abelian groups
of each order from $10$ to $256$ by invariant factors, runs the search on each, and
asserts for every group that the number of solutions is positive exactly when
Lemma~\ref{lem:seeds} finds a seed. On each of the \NYes{} groups with a seed it also
re-tests one solution found by the search from the definition, in Python, and builds and
tests the matrix of Proposition~\ref{prop:exist}.

\begin{center}
\begin{tabular}{lr}
\toprule
abelian groups of order $10$ to $256$ & \NTypes \\
\quad with a seed; all have solutions & \NYes \\
\quad seed-free; none has a solution & \NNo \\
canonical minus sets $N$ tried, all groups & \NMinus \\
calls of \textsc{Extend}, all groups & \NNodes \\
calls of \textsc{Extend}, seed-free groups & \NNodesNo \\
\bottomrule
\end{tabular}
\end{center}

The full run took 28 minutes on four cores (76 minutes of processor time). Its output file,
\texttt{receipts/w9-classification.json} (below, the \emph{receipt}), has one row per group with the number of
canonical minus sets, the number of calls and the number of solutions;
\texttt{w9\_classify.py -{}-check} repeats the run and compares. A second, independently
written search, the clean-room program of Section~\ref{sec:checks}(5)
(\texttt{cleanroom/search.cpp}, 402 lines of C++), has its own written completeness argument
(\texttt{cleanroom/ARGUMENT.md}): it normalises the minus set by translation and inversion as
above and also by coordinate automorphisms, and multiplies the count of an orbit of minus sets
by its size instead of dividing by stabilisers; it keeps one balance per class $\{d,d^{-1}\}$ of
differences, which vanishes for all classes exactly when all nonzero coefficients vanish; it
prunes with the analogous two counting bounds (on unordered pairs) and one further bound on the cross pairs still
available in a class; and it branches, like Lemma~\ref{lem:complete}, on a class whose balance
any completion must change. It agrees with the receipt on all \NTypes{} groups and runs in
about ten seconds. Table~\ref{tab:256}
lists the rows of order $256$, which is the largest order and the one that the reduction
needs in full.

\begin{table}[ht]
\centering
\caption{The $22$ abelian groups of order $256$. None has a solution.}\label{tab:256}
\small
\begin{tabular}{lrr}
\toprule
group & minus sets & calls\\
\midrule
\OrderTable
\bottomrule
\end{tabular}
\end{table}

\subsection{Checks of the program}\label{sec:checks}
The following do not replace a reading of the program, but each would be likely to expose
an error in it.
\begin{enumerate}
\item \emph{A second mode with no branching rule.} The same program has a mode that, for
each canonical $N$, tests every $6$-subset of $G\setminus N$ from the definition. On the
$24$ non-cyclic groups of order $12$ to $40$ and on $\Cy{13},\Cy{24},\Cy{26},\Cy{39}$ it
gives the same number of solutions as the search, nonzero in nine cases.
\item \emph{The cyclic classification.} On the cyclic groups of order $10$ to $256$ the
search finds solutions exactly when $13\mid v$ or $24\mid v$, in agreement with
\cite{AAMS08}.
\item \emph{A second program in another language.} A Python enumeration that shares no
code with the C++ program, uses no symmetry reduction inside the search and recomputes
all coefficients from the definition at every step agrees on $\Cy2\times\Cy6$,
$\Cy2\times\Cy8$, $\Cy4\times\Cy4$, $\Cy2\times\Cy{12}$, $\Cy2\times\Cy{16}$, $\Cy{13}$
and $\Cy{24}$.
\item \emph{A second method.} A separate program (JavaScript,
\texttt{w9\_independent\_review.cjs}) excludes every one of the \NNo{} seed-free groups
again without using the search above. For groups of order prime to $3$ it uses
McFarland's multiplier theorem in the form quoted in \cite[Result~3.2]{Tan18}: some
translate of $X$ is fixed by $g\mapsto g^{3}$, so $P$ and $N$ are unions of orbits of
this map, and it enumerates orbit unions. For seed-free groups of order divisible by $3$
the Sylow $3$-subgroup is cyclic. Write $H$ for the complement of the $3$-part. When the
Sylow $3$-subgroup has order at least $9$, \cite[Theorem~3.11]{AM01} moves the support into
$\Cy3\times H$; the program then projects to $H$, where no coefficient has absolute value
$3$ (by \cite[Lemma~3.4]{AM01}, applied after subtracting the sum of the subgroup of order
$3$), enumerates the possible images there and tests all their lifts. This second method depends on two further cited
theorems, so it is corroboration and not part of the proof; its details are in the file
\texttt{independent/W9-INDEPENDENT-REVIEW.md}.
\item \emph{A clean-room reimplementation.} An AI system of a different model family
(GPT) was given this paper and was not allowed to open the program, the driver or the
receipt. It wrote its own roster, its own search (canonical minus sets grouped into
orbits under coordinate automorphisms, differences folded into classes $\{d,d^{-1}\}$, a
different choice of $g$, an additional bound) with its own completeness argument, and
its own brute force. After committing its output it compared with the receipt: the two
agree on all \NTypes{} groups in existence, in the number of solutions for each group
(7{,}006{,}505 in total) and in the number of canonical minus sets. Its search makes
$151$ million calls and runs in a few seconds. We re-ran it and the comparison. Files:
\texttt{cleanroom/}.
\item \emph{Earlier runs.} The counts in the receipt agree, group by group, with the
earlier separate runs of the same program on the non-cyclic groups of order at most
$255$, on the cyclic groups, and on ten of the groups of order $256$.
\end{enumerate}

\section{What the claim rests on}\label{sec:status}

\subsection*{Dependencies}
Theorem~\ref{thm:main} as argued here depends on exactly three things.
\begin{enumerate}
\item Theorem~\ref{thm:ls}, from \cite{LS18}, in the form proved in the authors' preprint
of 10 October 2016 (see Remark~\ref{rem:source}); not compared with the journal version.
\item Sections~\ref{sec:constructions} and~\ref{sec:reduction} and
Lemma~\ref{lem:complete}, which are short and self-contained.
\item The correctness of the implementation of the search and of one run of it
(Proposition~\ref{prop:finite}).
\end{enumerate}
The classification of circulant weighing matrices of weight $9$ \cite{AAMS08} is not
used; the cyclic groups of order up to $256$ are searched like the others, and larger
cyclic groups are covered by the reduction. So the argument also gives a second,
computational, derivation of the existence statement of that classification.

\subsection*{Consequences for the published tables}
Arasu and Hollon's table of abelian groups of order at most $100$
\cite[Table~14]{AH13} leaves eleven cells of weight $9$ open. Tan \cite[Table~4]{Tan18}
settles four of them as non-existence ($\Cy2\times\Cy{22}$, $\Cy2\times\Cy{44}$,
$\Cy2\times\Cy2\times\Cy{22}$, $\Cy2\times\Cy{46}$). The remaining seven are
$\Cy2\times\Cy{16}$, $\Cy2\times\Cy{32}$, $\Cy4\times\Cy{16}$,
$\Cy2\times\Cy2\times\Cy{16}$, $\Cy8\times\Cy8$, $\Cy2\times\Cy{40}$ and
$\Cy4\times\Cy{20}$. All seven groups are seed-free, so by
Proposition~\ref{prop:finite} none carries a $W(G,9)$. These seven are the cells that remain open
relative to these two tables only. Of the $171$ filled weight-$9$ cells of Table~14, ten
have order below $10$ and agree with Lemma~\ref{lem:small}; the other $161$ agree with the
search. \texttt{check\_tables.py} repeats this comparison from a transcription of the
table and of Tan's weight-$9$ entries.

\subsection*{What has not been done}
\begin{itemize}
\item No human has read this text, the program or the cited proofs.
\item There is no proof log. The evidence for Proposition~\ref{prop:finite} is
computational: two programs written independently of each other, their receipts and
their re-runs.
\item Two literature searches were done by AI systems of different model families on
3 December 2026, with web search and open bibliographic databases (the lists of works
citing \cite{AAMS08}, \cite{AH13}, \cite{LS18} and \cite{Tan18} in OpenAlex and zbMATH
Open, arXiv, and the full texts of \cite{AH13}, \cite{AAMS08}, \cite{Hol10} and
\cite{Tan18}). They found no proof, disproof or announcement of Conjecture~3 or of
Theorem~\ref{thm:main}, no statement of the condition ``$G$ has an element of order
$24$'' for abelian groups, and no statement that the decomposition of
Theorem~\ref{thm:ls} has at most two blocks at weight $9$. The splits $5+4$ and $6+3$
of the weight do occur in the literature on periodic complementary ternary pairs of
weight nine. Georgiou and Stylianou \cite{GS26} (October 2026, building on the earlier work
of Georgiou and Koukouvinos and of Georgiou cited there) determine all lengths of pairs of
ternary sequences of total weight nine whose periodic autocorrelations sum to zero at every
nonzero shift. That is a different problem: their pairs live in cyclic groups and are not
required to satisfy $X_1\st{X_2}=0$. It is related to the two-block case of
Proposition~\ref{prop:reduce}, where the blocks have supports of sizes $5$ and $4$ or $6$ and
$3$. Not reached: MathSciNet, Google Scholar, and
the full texts of the theses of Ang (National University of Singapore, 2003; the abstract
mentions abelian groups with a cyclic Sylow subgroup) and Strassler (Bar-Ilan
University, 1997 or 1998). Unpublished material on this question would most likely be
there. The reports are \texttt{REVIEW.md} and \texttt{REVIEW-GPT-G3.md}. A further search
on 17 December 2026 (arXiv, OpenAlex and the ProofXiv archive, for work since 7 December 2026)
found nothing that changes this.
\item A Lean~4 formalization (\texttt{lean/}, written by a GPT model) proves, with no
axioms beyond the three standard ones of Lean and Mathlib,
Lemma~\ref{lem:basic}, Lemma~\ref{lem:small}, Lemma~\ref{lem:seeds},
Proposition~\ref{prop:exist}, and Proposition~\ref{prop:reduce} and
Corollary~\ref{cor:reduce} with Theorem~\ref{thm:ls} and
Proposition~\ref{prop:finite} as explicit hypotheses. It does not formalize those two
statements.
\item The method does not extend as it stands. At weight $16$ the bound of
Theorem~\ref{thm:ls} is $2^{15}$, and the same program needed $67$ million calls for
$\Cy{21}$ alone.
\end{itemize}

\subsection*{Use of AI}
The mathematics in Sections~\ref{sec:reduction} and~\ref{sec:finite}, the programs and
this text were produced by AI systems (Claude, Anthropic; the second method and the
clean-room reimplementation of Section~\ref{sec:checks}, the second referee report, the
second literature search and the Lean formalization were written by GPT models, OpenAI)
at the direction of the author. The author has not checked the mathematics, the programs
or the cited proofs.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}